\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The sharp Pu inequality for non-reversible Finsler metrics},
  pdfauthor={Sihan Chen},
  pdfsubject={Finsler systolic geometry and symplectic capacities}
}
\allowdisplaybreaks
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\RP}{\mathbb{RP}^{2}}
\newcommand{\HT}{\operatorname{Area}_{\mathrm{HT}}}
\newcommand{\sys}{\operatorname{sys}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Bdry}{\mathcal{B}}

\title[Pu's inequality for non-reversible Finsler metrics]{%
The sharp Pu inequality for non-reversible Finsler metrics}
\author{Sihan Chen}
\date{20 November 2026}

\begin{document}
\begin{abstract}
We prove the sharp Holmes--Thompson systolic inequality for every
Finsler metric on the real projective plane, with no reversibility
assumption. A smooth strongly convex metric attains equality exactly
when its geodesic flow is Zoll. The proof cuts along an oriented
systole and relates a quadratic boundary-distance integral to that
of the symmetrized boundary distance. A reversible metric built
from chords and a collar realizes the latter integral in the limit
while preserving the systolic lower bound. The result implies
the sharp Viterbo inequality for convex bodies in \(\mathbb C^2\)
invariant under multiplication by \(i\), with rigidity for smooth
equality cases.
\end{abstract}
\maketitle

\section{Introduction}

For a Finsler metric \(F\) on \(\RP\), let \(\sys(F)\) be the
infimum of the \(F\)-lengths of oriented noncontractible closed
curves. The Holmes--Thompson area \(\HT(F)\) is \(1/\pi\) times
the symplectic volume of the unit codisc bundle. In particular, it
agrees with the usual area for Riemannian metrics. We allow
continuous metrics whose fiberwise norms are asymmetric. A Zoll
metric in the smooth strongly convex class is one whose geodesic
flow on the unit sphere bundle has a common least positive period.

\begin{theorem}\label{thm:main}
Every continuous Finsler metric \(F\) on \(\RP\) satisfies
\begin{equation}\label{eq:pu}
           \HT(F)\ \geq\ \frac{2}{\pi}\,\sys(F)^2 .
\end{equation}
If \(F\) is smooth and strongly convex, equality holds if and only
if \(F\) is Zoll.
\end{theorem}

Pu proved \eqref{eq:pu} for Riemannian metrics \cite{Pu}. Ivanov
proved it for reversible Finsler metrics \cite[Theorem~3]{Ivanov}.
Lejarza Alonso established the non-reversible inequality under
a no-shortcut condition on a systolic loop
\cite[Theorem~5.13]{Lejarza2023} and stated the general inequality
in \cite[Conjecture~4.1]{Lejarza2024}. Chaidez and Tanny stated it
together with the smooth equality conjecture
\cite[Conjecture~3.10]{CT}.

\begin{corollary}\label{cor:viterbo}
Let \(X\subset\mathbb C^2\) be a convex body with \(iX=X\), and let
\(c_{\mathrm{EHZ}}\) be the normalized Ekeland--Hofer--Zehnder
capacity. Then
\begin{equation}\label{eq:viterbo}
                   c_{\mathrm{EHZ}}(X)^2\ \leq\ 2\vol_4(X).
\end{equation}
For smooth \(X\), equality holds if and only if its interior is
symplectomorphic to an open Euclidean ball.
\end{corollary}

The counterexample of Haim-Kislev and Ostrover to Viterbo's
volume--capacity conjecture \cite{Viterbo,HKO} raises the question
of which symmetries suffice for the sharp inequality. Chaidez and
Tanny established the inequality in dimension four under quaternionic
symmetry and reduced the cyclic \(i\)-invariant case to the
non-reversible Pu inequality \cite[Theorems~8 and~10]{CT}.

The main comparison is made on the cut disc. The directional
boundary distance \(d\) has a fixed value on one half of the
ordered boundary pairs. Its mixed derivative away from the
diagonal is a positive measure carried by the other half. These two
properties give the identity
\[
 \Bdry(d)=2\Bdry(q)-\frac{2}{\pi}\sys(F)^2,
 \qquad q(a,b)=\frac{d(a,b)+d(b,a)}{2},
\]
where \(\Bdry\) is the boundary integral defined in
\eqref{eq:Bdry}. Ivanov's cyclic maps give
\(\HT(F)\geq\Bdry(d)\). We construct closed reversible comparison
metrics with area tending to \(\Bdry(q)\) and systole at least
\(\sys(F)\).

\section{The boundary integral}

Let \(D\) be a smooth Finsler disc, possibly non-reversible.
Parametrize its boundary by an oriented smooth circle
\(\mathbb T_L=\R/L\mathbb Z\), and write \(d(a,b)\) for the
intrinsic directed distance from boundary point \(a\) to
boundary point \(b\). It is Lipschitz in both variables, since
paths along short boundary arcs have uniformly bounded lengths
in either orientation. For a Lipschitz function
\(h\colon\mathbb T_L^2\to\R\) define
\begin{equation}\label{eq:Bdry}
 \Bdry(h)=-\frac{1}{2\pi}\int_{\mathbb T_L^2}
                       \partial_a h\,\partial_b h\,\dd a\,\dd b.
\end{equation}
The derivatives here are weak derivatives.

\begin{lemma}\label{lem:cyclic}
The boundary distance of \(D\) satisfies
\(\HT(D)\geq\Bdry(d)\).
\end{lemma}
\begin{proof}
We use the cyclic-map estimate
\cite[Example~3.2 and Proposition~3.7]{Ivanov}. For any
positively cyclically ordered boundary points \(a_1,\ldots,a_N\),
the distance functions \(f_j(x)=d_D(a_j,x)\) satisfy
\[
 \HT(D)\ \geq\ \frac1{2\pi}\sum_{j=1}^N
                              \int_D \dd f_j\wedge\dd f_{j+1}
     =\frac1{2\pi}\sum_{j=1}^N\int_{\mathbb T_L}
                       d(a_j,b)\,\partial_b d(a_{j+1},b)\,\dd b .
\]
Indices in the sum are cyclic. The last equality is Stokes'
formula for Lipschitz functions. The cyclic-map estimate holds
for asymmetric norms and for arbitrary smooth disc boundaries.

Put \(\delta=L/N\) and take
\(a_j=x+(j-1)\delta\). Average over \(0\leq x<\delta\). The
right-hand side becomes
\[
 \frac1{2\pi\delta}
 \int_{\mathbb T_L^2}d(a,b)\,\partial_b d(a+\delta,b)\,\dd a\,\dd b .
\]
We may subtract \(d(a,b)\) from \(d(a+\delta,b)\) under the
\(b\)-derivative, because \(\int d(a,b)\partial_b d(a,b)\,\dd b=0\).
Integration by parts in \(b\) and convergence of Lipschitz difference
quotients in \(L^2\) now give \eqref{eq:Bdry}.
\end{proof}

\begin{lemma}\label{lem:mixed}
Let \(h\colon\mathbb T_L^2\to\R\) be Lipschitz, with \(h(a,a)=0\).
Suppose that \(\partial_a\partial_b h\) is a nonnegative
distribution off the diagonal. There is a finite nonnegative
measure \(\mu_h\) off the diagonal with two equal, absolutely
continuous marginals \(\alpha_h\) such that
\begin{equation}\label{eq:fullmeasure}
        \partial_a\partial_b h=\mu_h-\iota_*\alpha_h,
                \qquad \iota(a)=(a,a).
\end{equation}
In this case
\begin{equation}\label{eq:eval}
                    \Bdry(h)=\frac1{2\pi}\int h\,\dd\mu_h .
\end{equation}
The hypothesis holds for the directed boundary distance of
a Finsler disc.
\end{lemma}
\begin{proof}
For a.e.\ \(a\) the bounded function \(\partial_a h(a,\cdot)\)
has a nondecreasing representative on the circle cut at \(a\).
Indeed, on each rectangle away from the diagonal, testing the
mixed derivative with nonnegative product test functions gives
this monotonicity on almost every vertical slice. A countable
cover by such rectangles gives the assertion on the whole cut
circle for a.e.\ \(a\). Its positive derivative in the cut
circle has total mass at most \(2\|\partial_a h\|_\infty\).
Integrating these derivatives over \(a\) gives \(\mu_h\), with
first marginal bounded by \(2\|\partial_a h\|_\infty\,\dd a\).
The periodic distributional derivative in \(b\) has one further
term, the jump at \(b=a\), with mass equal to the negative of the
off-diagonal mass on that slice. Hence it has the form
\eqref{eq:fullmeasure} with the first marginal of \(\mu_h\).
Repeating the argument with \(a,b\) interchanged identifies the
second marginal with the first.

For \eqref{eq:eval}, mollify \(h\) on the torus. Its derivatives
converge in \(L^2\), the functions converge uniformly, and the
mollified mixed derivative converges weakly as a signed measure
with bounded total variation. Thus integration by parts gives
\(2\pi\Bdry(h)=\int h\,\dd(\partial_a\partial_b h)\).
The diagonal term vanishes. The same mollification argument
shows
\begin{equation}\label{eq:mixed-pairing}
 \int h_1\,\dd(\partial_a\partial_b h_2)
       =\int h_2\,\dd(\partial_a\partial_b h_1)
\end{equation}
whenever the \(h_j\) are Lipschitz and their mixed derivatives
are finite signed measures.

For a boundary distance, take four distinct boundary points in
cyclic order \(a_1,a_2,b_1,b_2\). Any path from \(a_1\) to \(b_1\)
in a disc meets every path from \(a_2\) to \(b_2\), by the
alternation of their endpoints. Switching the outgoing parts
at a meeting point, using paths of lengths arbitrarily close
to the two distances, gives
\[
 d(a_1,b_1)+d(a_2,b_2)\geq d(a_1,b_2)+d(a_2,b_1).
\]
Thus the mixed distributional derivative is nonnegative on
rectangles with separated source and target arcs. These rectangles
cover the complement of the diagonal.
\end{proof}

\section{A reversible metric with the averaged boundary distance}

The averaged boundary distance admits a Crofton representation.
This is a continuous form of the circular split representation
for finite metrics \cite{ChepoiFichet}.

Let \(E\) be the closed Euclidean unit disc with its boundary
parametrized by
\[
                   x(a)=\bigl(\cos(2\pi a/L),\sin(2\pi a/L)\bigr).
\]
Write \(r(a,b)\) for the shorter arclength distance on
\(\mathbb T_L\). We first treat a symmetric boundary function
\(q\) satisfying the hypotheses of Lemma~\ref{lem:mixed}. In
the application it is a metric. Denote by \(\mathcal L\) the set
of unoriented lines that meet the open disc. For \(a\ne b\),
let \(\lambda(a,b)\) be the line through \(x(a),x(b)\), and put
\begin{equation}\label{eq:nu}
                         \nu=\tfrac14\lambda_*\mu_q .
\end{equation}

\begin{lemma}\label{lem:crofton}
The mass of lines separating \(x(a)\) and \(x(b)\), counted
with \(\nu\), equals \(q(a,b)\). There are smooth strongly
convex reversible Finsler metrics \(G_j\) on \(E\) whose
boundary distances \(q_j\) converge uniformly to \(q\),
with \(q_j(a,b)\leq C r(a,b)\) for a fixed \(C\), and
\begin{equation}\label{eq:arealimit}
                         \lim_{j\to\infty}\HT(E,G_j)=\Bdry(q).
\end{equation}
\end{lemma}
\begin{proof}
For an arc \(A\) from \(a\) to \(b\), rectangle integration of
\eqref{eq:fullmeasure} gives
\[
 -2q(a,b)=(\partial_a\partial_b q)(A\times A)
                       =-\mu_q(A\times A^{c}).
\]
For the first equality one can mollify and pass to the limit.
The marginals are atomless, so the rectangle boundary has zero
mass for the mixed derivative. By symmetry of \(\mu_q\), the
total \(\mu_q\)-mass of pairs with exactly one endpoint in \(A\)
is \(4q(a,b)\). Except for the zero-mass case of a shared
endpoint, these pairs represent exactly the chords separating
\(x(a)\) and \(x(b)\). This proves the first assertion.

We describe a smooth approximation of the line measure
that controls the boundary distances. Restrict the endpoint
measure first to \(r(a,b)\geq\varepsilon_j\), where
\(\varepsilon_j\downarrow0\). Then average its pushforwards
by small simultaneous orientation-preserving circle
diffeomorphisms of the two endpoints. For example, use
smooth compactly supported probability densities in the
parameters \(z=(z_0,z_1,z_2)\), with support shrinking to
zero, for the maps
\[
     \phi_z(t)=t+z_0+z_1\sin(2\pi t/L)+z_2\cos(2\pi t/L)
                       \pmod L.
\]
The endpoint measures after averaging have smooth densities
supported away from the diagonal. To see this, for a fixed
distinct pair the parameter map to its two images has a
two-by-three matrix of rank two. The rank follows from the
distinctness of the sine and cosine pairs and the identical
first entry \(1\). On the compact set of retained pairs the
smaller singular value has a positive lower bound. Smooth
parameter integration along the fibers thus gives a smooth
density with uniform bounds on each derivative for this
fixed cutoff. One may equivalently use the coarea formula
on finitely many charts in the parameter space.

Pass to unoriented lines using \(\lambda\) and the factor
\(1/4\) in \eqref{eq:nu}. This yields smooth line densities
supported on lines a positive distance from tangency. Add
\(\beta_j/2\) times the measure \(\dd\theta\,\dd p\) on
lines meeting \(E^\circ\), with \(\beta_j>0\) tending to zero.
Here \(\theta\in[0,\pi)\) is the angle of a choice of unit
normal \(n_\theta\), and the line equation is
\(\langle n_\theta,x\rangle=p\). Let \(\nu_j\) be the resulting
line measure, with density \(w_j(\theta,p)\). The associated
Crofton norm \cite{AF} is
\begin{equation}\label{eq:line-norm}
 G_j(x,v)=\int_0^\pi |\langle n_\theta,v\rangle|\,
             w_j(\theta,\langle n_\theta,x\rangle)\,\dd\theta
\end{equation}
gives a reversible Finsler metric on \(E\). The added line
measure contributes \(\beta_j|v|\) to \(G_j\) and can be
represented by a constant line density on a neighborhood of
\(E\). Smoothness in \(v\ne0\) follows by shifting the angular
variable to put the nonsmooth factor at a fixed angle.
The positively weighted Euclidean norm gives a positive
second derivative transverse to the radial direction in
each fiber, which makes \(G_j\) strongly convex.

Coarea along a path shows that its \(G_j\)-length is the
\(\nu_j\)-weighted number of line crossings, counted with
multiplicity. A straight segment crosses each separating
line once, so it realizes the distance between its endpoints.
In particular \(q_j\) is the mass of the separating lines.
The endpoint cutoff removes a total mass tending to zero,
and the circular order is preserved by each \(\phi_z\).
Before adding the Euclidean term, the new boundary distance
is the average of the truncated boundary distance evaluated
at \(\phi_z^{-1}a,\phi_z^{-1}b\). It converges uniformly to \(q\)
by uniform continuity and the cutoff mass bound. It is
bounded by a constant times \(r(a,b)\) since the truncated
distances are bounded above by \(q\), \(q(a,a)=0\), and the
inverse diffeomorphisms have uniformly bounded Lipschitz
constants. The added Euclidean distances tend uniformly to
zero and satisfy the same type of bound.

For the area formula, the unit codisc at \(x\) in
\eqref{eq:line-norm} is the Minkowski integral of the segments
\([-n_\theta,n_\theta]\) with the indicated density. Its area
is twice the double integral of
\(\lvert\det(n_\theta,n_{\theta'})\rvert\) against these
two segment weights. This follows by approximating the
integral by finite sums of segments and using mixed area.
Integrating over \(E\) and changing variables from \(x\) to
the two normal offsets of lines with these angles gives
\begin{equation}\label{eq:intersect}
 \HT(E,G_j)=\frac{2}{\pi}
       \iint \ind_{\{\ell\ \mathrm{and}\ \ell'
                    \ \mathrm{cross\ in}\ E^\circ\}}
                                    \,\dd\nu_j(\ell)\,\dd\nu_j(\ell').
\end{equation}
The determinant is the Jacobian of the change of variables.
Parallel directions give zero in the determinant integral.

The line measures converge weakly in chord endpoint
coordinates, by the vanishing cutoff mass and the shrinking
supports of the averaging parameters. For a pair of chords
having four distinct endpoints, the crossing indicator is
locally constant as a function of these endpoints. The
exceptional set has \(\nu\otimes\nu\)-measure zero by the
atomless endpoint marginals. Thus the right-hand side of
\eqref{eq:intersect} converges to the corresponding integral
with \(\nu\). By the separation formula just proved,
the inner integral for \(\ell=\lambda(a,b)\) is \(q(a,b)\).
The limit is therefore \((1/(2\pi))\int q\,\dd\mu_q=\Bdry(q)\),
as asserted.
\end{proof}

\begin{lemma}\label{lem:comparison}
Suppose \(D\) is the disc obtained by cutting an oriented
noncontractible simple closed curve in a smooth Finsler
\(\RP\), and write \(s\) for the systole of the original metric.
Suppose further that the boundary identification is
\(a\sim a+L/2\) in the chosen parameter. For the intrinsic
directed boundary distance \(d\) of \(D\) and
\(q=(d+d^{\mathsf T})/2\),
\begin{equation}\label{eq:comparison}
                         \Bdry(q)\ \geq\ \frac{2}{\pi}s^2 .
\end{equation}
\end{lemma}
\begin{proof}
The function \(q\) is a symmetric metric, and it satisfies
Lemma~\ref{lem:mixed} because \(d\) and \(d^{\mathsf T}\) do.
Use the smooth reversible comparison metrics \(G_j\)
from Lemma~\ref{lem:crofton}. Write
\(\eta_j=\sup_{a,b}|q_j(a,b)-q(a,b)|\).
Choose \(H>0\) so that
\(q_j(a,b),q(a,b)\leq H r(a,b)\) for all \(j,a,b\).
Attach the collar \([0,1]\times\mathbb T_L\) to \(E\)
along the boundary at \(u=0\). Its length norm is
\[
              \tau_j|\dot u|+H|\dot a|,
                    \qquad \tau_j=\tfrac12(\eta_j+j^{-1}).
\]
Any path between two points \(a,b\) of the outer boundary
has length at least \(q(a,b)\) in this piecewise metric.
If it stays in the collar, this follows from the tangential
cost. Otherwise let \(a',b'\) be its first and last contacts
with the inner boundary. The initial and final portions
cost at least \(H r(a,a')+\tau_j\) and
\(H r(b',b)+\tau_j\), respectively. The middle portion costs
at least \(q_j(a',b')\), since any excursion into the collar
between inner-boundary points costs at least their
\(q_j\)-distance and can be replaced by a segment in \(E\).
Consequently the total cost is at least
\[
       H r(a,a')+q(a',b')+H r(b',b)\ \geq\ q(a,b).
\]
For this argument it suffices to use paths transverse to the
inner circle, since we will test smooth loops transverse to
both circles after making a smooth majorant.

The collar has Holmes--Thompson area
\(4 L H\tau_j/\pi\), which tends to zero. Glue the outer
boundary by \(a\sim a+L/2\). The piecewise norm has smooth
strongly convex reversible majorants on the quotient with
area arbitrarily close to the sum of the disc and collar
areas. Here is an explicit smoothing procedure. In the
collar, replace each absolute-value term by a Euclidean
norm of that term and a small positive multiple of the other
coordinate. Their sum majorizes the collar norm and converges
uniformly to it on unit vectors. The resulting norm is
constant in the collar coordinates and is invariant under
the change \((a,u-1)\mapsto(a+L/2,1-u)\) at the outer seam.
Near the inner seam use a large smooth Riemannian norm
dominating both of the adjacent norms on a fixed small
neighborhood, and interpolate to the adjacent norms with a
smooth cutoff in a thinner strip. The smoothing is a
pointwise majorant on both sides. For each fixed \(j\), the
area cost of this interpolation tends to zero with the
strip width. The regularized collar area tends to the stated
collar area by uniform convergence on its compact tangent
unit sphere. We thus obtain smooth reversible metrics
on \(\RP\) with areas at most
\(\HT(E,G_j)+4 L H\tau_j/\pi+j^{-1}\).

Consider a noncontractible loop for such a majorant.
By approximation we may take it smooth and transverse to
both seams, with finitely many crossings. It must cross the
outer seam, since the seam complement is an open disc.
Cutting the loop at that seam gives portions with ordered
outer-boundary endpoint pairs \((a_k,b_k)\). Their lengths
sum to at least \(\sum_k q(a_k,b_k)\). Replace those
portions in the original cut disc \(D\) by directed paths
from \(a_k\) to \(b_k\) of lengths approaching
\(d(a_k,b_k)\). The projected loop has the same nontrivial
homotopy class. Indeed, one may identify the two discs by a
boundary-preserving homeomorphism and then homotope each
portion with fixed endpoints in the disc. It follows that
\(\sum_k d(a_k,b_k)\geq s\). Reversing the ordered circuit
and making the same replacements shows
\(\sum_k d(b_k,a_k)\geq s\). Thus \(\sum_k q(a_k,b_k)\geq s\),
and the smooth comparison metric has systole at least \(s\).

Apply the reversible Pu inequality
\cite[Theorem~3]{Ivanov} to these smooth reversible metrics.
Their areas are at least \(2s^2/\pi\). Taking the limit using
\eqref{eq:arealimit} proves \eqref{eq:comparison}.
\end{proof}

\section{The sharp inequality and equality}

We first prove the sharp bound for a smooth strongly convex
\(F\). Set \(s=\sys(F)\). A shortest noncontractible oriented
loop exists by compactness and is a smooth closed geodesic
\cite[Theorem~3.5]{CT}.
It is embedded, because a self-intersection would split it into
two strictly shorter oriented loops of which at least one is
noncontractible. Cutting along this one-sided curve gives a
disc \(D\). The boundary goes twice around the loop. Orient and
parametrize it by forward arclength, so \(L=2s\) and the gluing
is \(a\sim a+s\). Let \(d\) be the intrinsic Finsler distance
of boundary points in \(D\), with the order of the arguments
indicating the direction.

If \(b=a+t\pmod L\) and \(0\leq t\leq s\), then
\begin{equation}\label{eq:forward}
                                d(a,b)=t.
\end{equation}
The forward boundary arc gives the upper bound. A shorter
directed path from \(a\) to \(b\), followed by the forward
boundary arc from \(b\) to \(a+s\), would project to a
noncontractible loop of length less than \(s\). To see the
homotopy class, the concatenated path in the disc is
homotopic relative to its endpoints to the boundary
half-circle from \(a\) to \(a+s\).

Set \(q=(d+d^{\mathsf T})/2\). By \eqref{eq:forward},
\(\mu_d\) has no mass on the open region of forward
separation \(0<t<s\). Thus \(d(b,a)=r(a,b)\) for
\(\mu_d\)-almost every \((a,b)\).
This also holds on the antipodal locus \(b=a+s\).
Since \(\partial_a\partial_b r\) is twice Lebesgue measure
on the antipodal graph minus twice Lebesgue measure on
the diagonal, \eqref{eq:mixed-pairing} gives
\[
 \int r\,\dd\mu_d
   =\int d\,\dd(\partial_a\partial_b r)
   =2\int_{\mathbb T_L} d(a,a+s)\,\dd a
   =4s^2 .
\]
Here \(r\) vanishes on the diagonal. By symmetry of \(q\)
and \(\mu_q=(\mu_d+\mu_{d^{\mathsf T}})/2\), we have
\(\int q\,\dd\mu_d=\int q\,\dd\mu_q\).
It follows from \eqref{eq:eval} that
\begin{equation}\label{eq:exactidentity}
              \Bdry(d)=2\Bdry(q)-\frac{2}{\pi}s^2 .
\end{equation}
Lemmas~\ref{lem:cyclic} and~\ref{lem:comparison} now imply
\[
       \HT(F)=\HT(D)\geq\Bdry(d)
                        \geq \frac{2}{\pi}s^2 .
\]
The cut has zero area. Positive continuous Finsler norms
on a compact manifold are uniform limits on tangent unit
vectors of smooth strongly convex norms. This follows by
local convolution in the base and angular variables,
adding a vanishing Euclidean norm in each chart and
combining the norms by a partition of unity. The
approximating norms are bounded above and below by
multiples of \(F\) with constants tending to one.
Thus their systoles converge to \(\sys(F)\), and the areas
converge by the corresponding inclusions of the unit
codiscs. This proves \eqref{eq:pu} for continuous metrics.

We next prove rigidity for a smooth strongly convex
metric. Let \(\Sigma=S_F^*\RP\) be its unit cosphere bundle
and \(\alpha\) the restriction to \(\Sigma\) of the
canonical one-form. The Reeb flow of \(\alpha\) is the
lift of the unit-speed geodesic flow. Its periods are
geodesic lengths, and Stokes' theorem gives
\begin{equation}\label{eq:contactarea}
              \HT(F)=\frac{1}{2\pi}\int_\Sigma\alpha\wedge\dd\alpha .
\end{equation}
Let \(Z\) be the union of the lifts of the noncontractible
closed geodesics of length \(s\). This is closed by
compactness and continuous dependence of the geodesic
flow. Noncontractibility of the projections is locally
constant under uniform convergence of closed curves.

Suppose \(F\) attains equality and \(Z\ne\Sigma\).
Choose a smooth nonnegative nonzero function \(\chi\) on
\(\Sigma\) with support disjoint from \(Z\).
The contact form \(\alpha_\epsilon=(1-\epsilon\chi)\alpha\)
is the pullback of the canonical one-form on the radial
deformation \(p\mapsto(1-\epsilon\chi(p))p\) of the cosphere.
For sufficiently small positive \(\epsilon\) this
deformation defines a smooth strongly convex Finsler
metric \(F_\epsilon\). Since the perturbation is small in
\(C^\infty\), the positive curvature of the original
fiberwise cospheres persists. As
\(\alpha_\epsilon\wedge\dd\alpha_\epsilon
 =(1-\epsilon\chi)^2\alpha\wedge\dd\alpha\), the area
strictly decreases by \eqref{eq:contactarea}.

For all sufficiently small \(\epsilon\) the new systole
is still \(s\). Orbits comprising \(Z\) are unchanged.
If along a sequence tending to zero there were a
shorter noncontractible geodesic, its lift to the
deformed flow on \(\Sigma\) would meet
\(\operatorname{supp}\chi\). Otherwise it would be an
unperturbed orbit. Start each such trajectory at a
point of that support. By uniform multiplicative
comparison of \(F_\epsilon\) with \(F\), the shorter
periods tend to \(s\). After taking a subsequence,
the trajectories converge to a closed orbit of period
\(s\) for \(\alpha\), with noncontractible projection,
that meets \(\operatorname{supp}\chi\). This contradicts
the choice of support. The smaller area at unchanged
systole would contradict \eqref{eq:pu}. Hence \(Z=\Sigma\)
and the geodesic flow is Zoll. Every prime orbit projects
to a noncontractible loop and has length \(s\).

Conversely, suppose that \(F\) is Zoll, of least period
\(T\). The Reeb flow gives a free circle action on
\(\Sigma\) with oriented surface quotient \(B\).
The total space \(\Sigma\) has fundamental group
\(\mathbb Z/4\). Indeed, the unit tangent bundle of
\(S^2\) is \(SO(3)\), and the deck transformation of
the unit bundle over \(\RP\) sends the frame
\((x,v,x\times v)\) to \((-x,-v,x\times v)\).
This rotation of order two lifts to an element of
order four in the double cover of \(SO(3)\).
The resulting fundamental group is the same for
every Finsler unit cosphere bundle over \(\RP\).
It follows that \(\pi_1(B)\) is finite and \(B\)
is a \(2\)-sphere. The Euler number of the Reeb
circle bundle has absolute value four by its homotopy
sequence. A Reeb fiber generates \(\pi_1(\Sigma)\),
and its image in \(\pi_1(\RP)\) is nontrivial because
the bundle projection \(\Sigma\to\RP\) surjects on
fundamental groups. Thus \(s=T\). The connection form
\(\alpha/T\), with integral one along each fiber,
then gives
\[
                     \int_\Sigma\alpha\wedge\dd\alpha=4T^2 .
\]
Together with \eqref{eq:contactarea} this gives equality
in \eqref{eq:pu} and completes Theorem~\ref{thm:main}.

\section{The four-dimensional capacity consequence}

We give the constants in Corollary~\ref{cor:viterbo}.
For smooth \(X\), origin symmetry follows from \(i^2=-1\), and the
origin is in the interior by convexity. The quaternionic construction of
Chaidez and Tanny \cite[Section~4 and Theorem~10]{CT}
gives a strict contact four-sheeted covering of
the unit cosphere bundle of a smooth strongly convex,
possibly asymmetric Finsler metric \(F_X\) on \(\RP\)
by \(\partial X\). The form on \(\partial X\) is the
standard radial Liouville form. In particular,
\[
                 \vol_4(X)=4\pi\HT(F_X).
\]
A systolic geodesic on \((\RP,F_X)\), lifted to the
unit cosphere bundle and then to \(\partial X\), has
a closed lift after at most four iterations. The
capacity is the least positive Reeb action on
\(\partial X\), so Theorem~\ref{thm:main} gives
\[
                 c_{\mathrm{EHZ}}(X)^2
             \leq 16\sys(F_X)^2
             \leq 8\pi\HT(F_X)
              = 2\vol_4(X).
\]
Equality implies that \(F_X\) is Zoll and that
\(c_{\mathrm{EHZ}}(X)=4\sys(F_X)\). Every prime Reeb
orbit downstairs then has a lift closing first after
four iterations, since any shorter closing lift would
contradict this capacity value. All Reeb orbits upstairs
therefore have the same least period. The smooth Zoll
ball characterization \cite[Proposition~4.3]{ABHS}
identifies the interior with a symplectic ball. Conversely,
a symplectomorphism to a ball preserves capacity and
volume and hence gives equality. Finally, every convex
\(X\) with \(iX=X\) is a Hausdorff limit of smooth,
uniformly convex bodies with that same symmetry. One
can smooth its support function by rotational convolution,
average over the cyclic group, and add a vanishing
positive multiple of the ball. The volume and
\(c_{\mathrm{EHZ}}\) are continuous under this
approximation, so \eqref{eq:viterbo} holds for every
body in the stated class.

\section*{Declaration on generative AI}
ChatGPT (OpenAI) was used to search the literature, develop and
check the boundary-distance argument, and draft the manuscript.

\end{document}